\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\ifdefined\CXXFallbackFonts
  \usepackage{mathptmx,amssymb,courier}
\else
  \IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\fi
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Finite-data ambiguity of Green-function topology in local isospectral fermion models},pdfauthor={Mark Gladden},pdfsubject={C136 / CXS61-03b}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\supp}{supp}

\newcommand{\T}{\mathbb T}
\newcommand{\id}{I}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Wcal}{\mathcal W}
\newcommand{\Vcal}{\mathcal V}
\newcommand{\Ggap}{\gamma_G}
\title{Finite-data ambiguity of Green-function topology\\in local isospectral fermion models}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We construct local, charge-conserving interacting fermion Hamiltonians for which exact Green data at finitely many imaginary frequencies do not determine the zero-frequency Green Chern number. For any prescribed finite query set and moment order, the full electron matrices agree at every momentum, while their nonsingular zero-frequency matrices realize prescribed sign bundles. The models also share one product ground state and the complete joint energy/charge spectrum. The mechanism combines positive spectral measures with identical finite data and unequal inverse moments, a physical charged-sector embedding, and finite-depth circuits that fix the state but change electron transition weights. Classical fixed-pole approximation gives the sharp worst-case scalar separation. Within this separate particle/hole construction, maintaining a uniformly positive Green-gap margin at fixed physical gap requires at least quadratic spectral-bandwidth growth with moment order; quadratic growth suffices with logarithmically many orbitals per site. An example with ten orbitals per site, forty per circuit cell, has Green Chern numbers $+1,0,-1$ at identical measured data. A low-frequency certificate resolves the ambiguity when additional gap information is available. All models remain in one trivial physical phase. The construction permits high-order interactions, and its positive-margin sequence has growing local norm.
\end{abstract}
\vspace{0.8em}]

\section{Introduction}\label{sec:intro}
Imaginary-frequency Green functions are natural inputs to numerical many-body calculations. A finite calculation supplies finitely many frequency matrices, often supplemented by equal-time information or high-frequency moments. Even if those data are exact and satisfy spectral positivity, they need not specify a unique continuation. A more focused question is whether all compatible microscopic models nevertheless have the same zero-frequency Green Chern number. We give a constructive negative answer and quantify the spectral resources that keep the examples separated from a singular Green matrix. Here ``finite data'' counts frequency queries and moment orders: the entire matrix-valued momentum fields are known exactly. The query design is prescribed, while the common observed values and model resources are constructed. Figure~\ref{fig:observation} summarizes one such family.

\begin{figure*}[t]
\centering\includegraphics[width=\textwidth]{c136_observation.pdf}
\caption{Identical prescribed observations with different Green topology. Left: full-matrix differences in the forty-orbital example, relative to the $C_G=+1$ model, at the illustrative momentum $k=(0.37,-0.91)$. The differences vanish exactly at the prescribed frequency $\omega=1$; the construction proves this at every momentum, together with moments through order eight. Right: information fixed across the family and the different zero-frequency Green Chern numbers. The curves evaluate Eq.~\eqref{eq:fullgreen}; their single momentum is illustrative, and the Chern values follow from the uniform homotopy proof. All three ground states have zero Hall response.}\label{fig:observation}
\end{figure*}

The continuation problem and its positivity constraints are established subjects. Fei, Yeh, and Gull parametrize scalar Nevanlinna interpolants and exhibit the remaining freedom after finite interpolation~\cite{Fei2021}. Fei, Yeh, Zgid, and Gull extend the analysis to full matrix-valued functions~\cite{FeiMatrix2021}. Their treatments impose causality on the full matrix and distinguish interpolation freedom from numerical instability; some exceptional finite-data problems even have a unique continuation. Compact shared-pole methods provide effective matrix continuations under a specified approximation tolerance~\cite{ZhangYuGull2024}. Our result identifies exact indistinguishability within an explicitly constructed microscopic family. It does not assert failure for every data set or for a fixed, sufficiently constrained finite-pole model class.

There is a second, logically separate question: whether a Green-function integer equals a physical many-body response. Gurarie established the importance of Green zeros in interacting topological invariants~\cite{Gurarie2011}. You, Wang, Oon, and Xu exhibited changes of Green-function topological numbers across interaction-smoothed transitions~\cite{You2014}. He, Wu, Meng, and Lu found nonzero Green-based spin Chern numbers in trivial singlet phases~\cite{He2016}. Zhao, Mai, Bradlyn, and Phillips showed explicitly that a Green invariant can change while the many-body ground state and Hall response stay fixed~\cite{Zhao2023}. Bollmann, Setty, Seifert, and K\"onig gave a local fractionalized model separating Green-zero topology from quantized transport~\cite{Bollmann2024}. Pangburn and Gingras further show, in coupled interacting SSH chains, that a many-body interaction can remove edge topology while a Green-zero diagnostic remains unchanged, emphasizing the different Fock sectors probed by the observables~\cite{PangburnGingras2026}. These examples establish the need for hypotheses when interpreting Green topology as a physical phase label. In our family the common state is an atomic product state and the Hall response vanishes.

The result pursued here is the simultaneous control of microscopic locality, the full electron matrix, finite data, and the complete spectrum. At each fixed resource setting, one atomic Hamiltonian is conjugated by several charge-conserving circuits. Every circuit fixes the same ground state. The entire joint energy/charge spectrum is therefore shared, including multiplicities and the many-body gap. The canonical electron probes are held fixed. The circuit changes their transition matrix elements among unchanged excitation energies. Two positive spectral distributions erase this change at the specified frequencies and moments, while their unequal inverse moments preserve it at zero frequency. Related circuit constructions by K\"onig and Mitra produce topological Floquet Green zeros with pole bands flat to the stated perturbative order~\cite{KonigMitra2026}. Their work concerns driven BDI chains; the present equilibrium construction enforces exact isospectrality and prescribed finite electron data.

This realization also exposes a cost. For spectra on a fixed positive interval, moment matching suppresses the available inverse-moment difference exponentially. We evaluate the exact budget by specializing classical polynomial and fixed-pole rational approximation~\cite{Kraus2012,VanDeun2008,WuYang2021}. At a fixed physical gap and fixed query frequencies, a uniformly positive Green-gap margin as the moment order grows requires at least quadratic growth of the upper spectral scale within this construction. The associated Fock-space embedding uses only logarithmically many electron orbitals, but its local energy scale grows quadratically. The result is a resource statement for a specified architecture, not a universal lower bound on interacting matter.

Section~\ref{sec:statement} states the microscopic result and fixes the observation model. Section~\ref{sec:construction} derives it from a positive finite spectral pair and a local charged-defect circuit. Section~\ref{sec:budget} gives the sharp scalar budget and its physical consequences. Section~\ref{sec:example} presents a concrete family, followed by a resolving measurement in Section~\ref{sec:certificate}. Detailed approximation and circuit arguments appear in the appendices. The supporting notes preserve earlier results concerning one-particle density matrices, four-pole realizations, and boundary kernels without making them prerequisites for the present paper.

\section{Observation model and main result}\label{sec:statement}
\subsection{Full electron data and two different gaps}
Consider a two-dimensional periodic lattice with finitely many physical complex fermions per site, ordinary on-site \(U(1)\) charge, and a unique ground state \(\ket{\Psi_0}\). We set the chemical potential and the ground-state energy to zero in the constructed models. With compound site/orbital indices \(i,j\), the zero-temperature Green matrix is
\begin{equation}\label{eq:lehmann}
\begin{aligned}
G_{ij}(z)={}&
\bra{\Psi_0}c_i(z-H)^{-1}c_j^\dagger\ket{\Psi_0}\\
&+\bra{\Psi_0}c_j^\dagger(z+H)^{-1}c_i\ket{\Psi_0}.
\end{aligned}
\end{equation}
The resolvents act in the charged sectors reached by electron addition and removal. Every physical electron field is included, in one fixed physical orbital basis shared by all models. After choosing a common circuit unit cell, \(G(z,k)\) denotes its complete Bloch matrix.

For matrices, \(\re X=(X+X^\dagger)/2\) and \(\im X=(X-X^\dagger)/(2i)\) denote the Hermitian parts. A star without a dagger denotes entrywise complex conjugation.

Write the large-\(z\) expansion as
\begin{equation}\label{eq:moments}
G(z,k)=\sum_{r\ge0}\frac{\mu_r(k)}{z^{r+1}},
\qquad \mu_0(k)=\id.
\end{equation}
The prescribed observations are \(G(i\omega,k)\) for a finite set \(\Wcal\subset(0,\infty)\), and \(\mu_0(k),\ldots,\mu_M(k)\), all at every momentum. Hermitian spectral measures imply \(G(-i\omega,k)=G(i\omega,k)^\dagger\), hence the corresponding negative-frequency matching. The variable \(\omega\) is an imaginary-frequency query at zero temperature; the statement is not about finite-temperature Matsubara correlators.

If \(G(0,k)\) is nonsingular, define
\begin{equation}\label{eq:chern}
\begin{aligned}
P_G(k)&=\mathbf1_{(0,\infty)}(G(0,k)),\\
C_G&=\frac{1}{2\pi i}\int_{\T^2}
\tr\bigl(P_G[\partial_{k_x}P_G,\partial_{k_y}P_G]\bigr)\,d^2k .
\end{aligned}
\end{equation}
Thus \(P_G\) is the occupied projector of \(-G(0,k)^{-1}\). We use the same orientation for target sign bundles and numerical lattice-link calculations. Wang and Zhang's zero-frequency deformation identifies this integer with the frequency-dependent Green invariant when the imaginary-axis Green matrix is nonsingular~\cite{WangZhang2012}. Blason and Fabrizio give a complementary quasiparticle reformulation, while explicitly qualifying the relation to Hall conductance outside perturbation theory~\cite{Blason2023}. These deformations concern invariants of \(G\); identifying them with a response requires the relevant physical hypotheses.

The physical many-body gap \(\Delta_{\rm mb}\) is an energy. The diagnostic gap
\begin{equation}\label{eq:ggap}
\Ggap=\min_{k}\min_{\lambda\in\spec G(0,k)}|\lambda|
\end{equation}
has units of inverse energy. A lower bound on one is not a lower bound on the other.

\subsection{Microscopic finite-data ambiguity}
\begin{theorem}[Fixed data, state, and spectrum]\label{thm:main}
Fix a nonnegative integer \(M\), a finite set \(\Wcal\subset(0,\infty)\), \(0<a<b<\infty\), and \(\Lambda>0\). Let \(\{h_\alpha\}\) be a finite collection of periodic finite-range Hermitian target operators, each gapped about zero. There are a common finite number \(n=2m\) of physical fermions per site, an atomic Hamiltonian \(H_{\rm at}\), and charge-conserving finite-depth local circuits \(V_\alpha\), such that \(H_\alpha=V_\alpha H_{\rm at}V_\alpha^\dagger\) has the following properties.

All \(H_\alpha\) share the unique product ground state
\begin{equation}\label{eq:seed}
\ket{\Psi_0}=\bigotimes_x\ket{g}_x,\qquad
\ket{g}=\frac{\ket{1^m0^m}+\ket{0^m1^m}}{\sqrt2},
\end{equation}
and the complete joint energy/charge spectrum, including multiplicities. Their full many-body gap is \(\Delta_{\rm mb}=\Lambda a/2\), and their on-site atomic norm is
\(\max\{\Lambda a,\Lambda b/2\}\). Conjugated local terms have the same norm. The state and spectral statements hold on each compatible finite torus and on open samples defined by the available circuit gates. The Chern statement below concerns the periodic bulk Bloch family.

The full Green matrices have poles only in the common flat set \(\{\pm\Lambda e_j/2\}_{j=0}^{N-1}\), where
\begin{equation}\label{eq:nodecount}
N=M+2|\Wcal|+2,\qquad
a=e_0<\cdots<e_{N-1}=b.
\end{equation}
The matrices \(G_\alpha(i\omega,k)\), \(\omega\in\Wcal\), and \(\mu_{\alpha,r}(k)\), \(0\le r\le M\), are independent of \(\alpha\). They are scalar in the full electron space. Every equal-time ground-state correlation also agrees.

After padding each target with trivial positive bands and passing to the common unit cell, the positive bundle of \(G_\alpha(0,k)\) is homotopic to that of \(h_\alpha(k)\). In particular, targets with different positive-bundle Chern numbers give different \(C_G\) with identical prescribed data. All \(H_\alpha\) lie in the same trivial physical phase.
\end{theorem}

The common data values are constructed, the query frequencies are prescribed in advance, and matching holds at every momentum. Resources may depend on \(M,\Wcal\), and the target collection. Locality and depth are uniform in lattice volume; interaction order need not be small. Isospectrality compares targets at fixed resources. Increasing the number of constraints may require a new local Hilbert space and a new atomic spectrum.

For the half-filled seed, the full one-particle density matrix is \(\rho=\id/2\). It is exactly fixed but has no gap at occupation \(1/2\). No density-matrix Chern number is assigned to this seed. The purity-gap hypothesis in the density-matrix classification of Hannukainen, Mart\'inez, Bardarson, and Kvorning is therefore absent~\cite{Hannukainen2024}. An earlier, different seed with a gapped density matrix is described in the deferred-findings note.

\section{Construction and proof}\label{sec:construction}
The proof has three ingredients. A scalar interpolation identity supplies two positive measures with identical observations and different inverse moments. Charged states of the physical on-site Fock space realize these measures without extra electron fields. Finally, local circuits change their matrix weights so that the inverse-moment difference multiplies a kernel with the desired sign bundle. The scalar part fixes what is hidden; the circuit fixes its topology.

\subsection{A positive spectral pair with hidden inverse moment}
Set \(s_0=\Lambda/2\) and
\(\Bcal=\{\omega/s_0:\omega\in\Wcal\}\). The elements of \(\Bcal\) are dimensionless positive query magnitudes. Let \(s=|\Bcal|\), \(N=M+2s+2\), and choose the ordered nodes in \eqref{eq:nodecount}. Define
\begin{equation}\label{eq:pq}
\begin{aligned}
P(z)&=\prod_{\beta\in\Bcal}(z^2+\beta^2),&
Q(z)&=\prod_{j=0}^{N-1}(z-e_j),\\
\sigma&=(-1)^{N-1},&
d_j&=\frac{\sigma P(e_j)}{Q'(e_j)}.
\end{aligned}
\end{equation}
The empty product is one. Since \(P(e_j)>0\), the residues \(d_j\) alternate in sign, starting positive at \(e_0\). Partial fractions give the exact identity
\begin{equation}\label{eq:partial}
R(z):=\sum_j\frac{d_j}{z-e_j}=\frac{\sigma P(z)}{Q(z)}.
\end{equation}
The degree difference is \(M+2\). Expanding at infinity, and evaluating at the numerator roots, yields
\begin{equation}\label{eq:cancellation}
\sum_jd_je_j^r=0\ (0\le r\le M),\qquad
R(\pm i\beta)=0\ (\beta\in\Bcal).
\end{equation}
In particular, the positive and negative masses agree. Put
\begin{equation}\label{eq:weights}
\begin{aligned}
S&=\sum_j\max(d_j,0),\\
u_j&=\frac{\max(d_j,0)}S,\qquad
v_j=\frac{\max(-d_j,0)}S.
\end{aligned}
\end{equation}
These are nonnegative unit-mass weights with disjoint supports. Their common moments and unequal inverse moments satisfy
\begin{equation}\label{eq:scalar}
\begin{aligned}
\sum_ju_je_j^r&=\sum_jv_je_j^r=:m_r
&& (0\le r\le M),\\
\sum_j\frac{u_j}{\pm i\beta-e_j}
&=\sum_j\frac{v_j}{\pm i\beta-e_j}
&& (\beta\in\Bcal),\\
\delta:=\sum_j\frac{u_j-v_j}{e_j}
&=\frac{P(0)}{S\prod_je_j}>0 .
\end{aligned}
\end{equation}
One can derive \(S>0\) directly from the nonzero inverse identity rather than assume a sign pattern. This is the route used in the supplied formalization (Section~\ref{sec:verification}). The scalar construction is rational interpolation and moment cancellation; its role is to provide positive measures that can be embedded physically.

\subsection{Embedding the spectral measures in charged Fock space}
For \(m\ge2\), the two determinants in \eqref{eq:seed} differ in at least four occupations. A one-body operator cannot connect them, so
\begin{equation}\label{eq:bright}
\begin{aligned}
\rho&=\tfrac12\id_n,\\
\ket{b_a^p}&=\sqrt2\,c_a^\dagger\ket{g},&
\ket{b_a^h}&=\sqrt2\,c_a\ket{g}
\end{aligned}
\end{equation}
are orthonormal lists in the charge-\(m+1\) and charge-\(m-1\) sectors. Each charged sector has dimension \(\binom{2m}{m-1}\). Choose \(m\) sufficiently large that \(n\) accommodates the padded targets and
\begin{equation}\label{eq:capacity}
\binom{2m}{m-1}\ge 2mN=nN.
\end{equation}
In each sector, allocate an orthogonal \(N\)-dimensional physical subspace to each of the \(n\) prescribed bright vectors. A unitary basis completion supplies eigenvectors \(\ket{e_j,a}\) and orthonormal dark vectors \(\ket{d_a}\) with
\begin{equation}\label{eq:embedding}
\ket{b_a}=\sum_j\sqrt{u_j}\ket{e_j,a},\qquad
\ket{d_a}=\sum_j\sqrt{v_j}\ket{e_j,a}.
\end{equation}
The lists in \eqref{eq:embedding} are orthogonal because \(u_jv_j=0\). The labels \(j\) refer to many-body states of the existing electron orbitals; they introduce no auxiliary electron fields.

Let \(D\ket{e_j,a}=e_j\ket{e_j,a}\), and let \(\mathcal C\) be the span of the bright and dark lists in one charged sector. For \(w_{0j}=u_j\), \(w_{1j}=v_j\), put \(f_\ell(z)=\sum_jw_{\ell j}/(z-e_j)\). Then
\begin{equation}\label{eq:compression}
P_{\mathcal C}(z-D)^{-1}P_{\mathcal C}
=\diag(f_0(z)\id_n,f_1(z)\id_n).
\end{equation}
This is a compression of the full resolvent. The space \(\mathcal C\) need not be invariant under \(D\), so replacing \eqref{eq:compression} by the inverse of a compressed two-level Hamiltonian would be incorrect.

Enlarged resolvents also appear in the pole-expansion method of Wang, Jiang, Dai, and Xie~\cite{WangPole2012}, where an auxiliary noninteracting Hamiltonian represents a local self-energy. Here the enlarged states are actual charged many-body states in the physical on-site Fock space. Equation~\eqref{eq:compression} follows directly from their spectral decomposition, without a self-energy approximation.

In both charged sectors assign the eigenstates \(\ket{e_j,a}\) energies \(s_0e_j\). Give \(\ket{g}\) energy zero and every remaining local state energy \(\Lambda a\). The resulting atomic Hamiltonian \(H_{\rm at}=\sum_xH_{{\rm at},x}\) is a sum of commuting on-site positive operators, each a weighted sum of orthogonal projectors. The gap, norm, uniqueness, and charge conservation in Theorem~\ref{thm:main} follow immediately.

\subsection{Local gates that fix the ground state}
For either charged sector, use odd local transitions
\(b_a^\dagger=\ket{b_a}\bra g\) and
\(d_a^\dagger=\ket{d_a}\bra g\). The superscript denotes creation of a defect; a hole defect lowers physical electron charge. A directed bright-to-dark bond transfer has anti-Hermitian generator
\begin{equation}\label{eq:gate}
S_{xy}(B)=\sum_{ab}B_{ab}d_{y,a}^\dagger b_{x,b}
-\mathrm{h.c.}
\end{equation}
It is even and charge conserving. It moves a charged defect from one site to the other, annihilates the all-\(g\) product state, and preserves the number of sites different from \(g\). On-site bright/dark rotations have the same properties. Fermionic signs are fixed using the graded tensor product and the global defect states \(b_i^\dagger\ket{\Psi_0}\), \(d_i^\dagger\ket{\Psi_0}\).

Treat the target \(h\) as a dimensionless design kernel. Finite spatial range and periodicity allow a finite periodic bond coloring, after finite cell enlargement if needed. Thus \(h=\sum_{\ell=1}^{J}h_\ell\) decomposes into an on-site Hermitian layer and finitely many Hermitian matching-bond layers, each with disjoint bond supports. The coloring, and hence the depth, is independent of lattice volume. Choose the particle and hole maps, in real-space compound indices, to be
\begin{equation}\label{eq:targetmaps}
T_p=c\id+h,\qquad T_h=(c\id-h)^*,\qquad c>0 .
\end{equation}
Here the star means entrywise complex conjugation. The one-defect generator associated with a Hermitian layer is
\begin{equation}\label{eq:walkgenerator}
\mathsf S_\ell=
\begin{pmatrix}0&-h_\ell\\h_\ell&0\end{pmatrix},
\end{equation}
with a commuting \(c\id\) rotation and the signs prescribed by \eqref{eq:targetmaps}. The physical gates implement this walk exactly in the bright/dark subspace and act trivially on the remaining one-defect states.

Let \(V_h\) be their ordered product and set
\begin{equation}\label{eq:conjugation}
H_h=V_hH_{\rm at}V_h^\dagger,\qquad
V_h\ket{\Psi_0}=\ket{\Psi_0}.
\end{equation}
We compare the Hamiltonians using the same canonical electron fields \(c_i\); those observables are not conjugated with the Hamiltonian. The unitary equivalence therefore preserves energies while changing the matrix elements of the specified probes. Finite depth bounds the support of every conjugated on-site term independently of volume. The terms still commute. Since \(V_h\) commutes with total charge, unitary conjugation preserves the joint energy/charge spectrum, not only the unlabelled energy eigenvalues. The same construction on an open sample retains the whole many-body gap. No low-density or mean-field approximation is used.

\subsection{Exact full-electron Green matrix}
Let \(U_p,U_h\) be the particle and hole code walks, and let \(P_b,P_d\) denote bright and dark projections. Define the positive contractions
\begin{equation}\label{eq:kernels}
\begin{aligned}
K_p&=P_bU_pP_dU_p^\dagger P_b,\\
\widehat K_h&=(P_bU_hP_dU_h^\dagger P_b)^{\mathsf T}.
\end{aligned}
\end{equation}
The transpose is in real space. If \(R_h=P_bU_hP_dU_h^\dagger P_b\) is the raw hole contraction, its Bloch form obeys
\[
\widehat K_h(k)=R_h(-k)^{\mathsf T}.
\]
This momentum reversal and transpose implement the electron indices in the hole term of \eqref{eq:lehmann}.

With \(w_0=u,w_1=v\), set
\begin{equation}\label{eq:sectorresolvents}
f_{p\ell}(z)=\sum_j\frac{w_{\ell j}}{z-s_0e_j},
\qquad
f_{h\ell}(z)=\sum_j\frac{w_{\ell j}}{z+s_0e_j}.
\end{equation}
To see the physical compression explicitly, let \(J_b\) inject the normalized bright states in the one-defect sector and let \(J=(J_b,J_d)\) inject the bright/dark space. Electron addition is \(J_b/\sqrt2\). Since the gates preserve this space and act there as \(U_p\), the particle term is
\begin{equation}\label{eq:physicalbridge}
\begin{aligned}
G_p(z)&=\tfrac12 J_b^\dagger V_h(z-H_{\rm at})^{-1}V_h^\dagger J_b\\
&=\tfrac12 P_bU_p
\begin{pmatrix}f_{p0}(z)\id&0\\0&f_{p1}(z)\id\end{pmatrix}
U_p^\dagger P_b .
\end{aligned}
\end{equation}
Here the second line uses the full-resolvent compression \eqref{eq:compression}; it does not require the code space to be invariant under \(H_{\rm at}\). Code unitarity gives \(P_bU_pP_bU_p^\dagger P_b=\id-K_p\). Repeating the calculation for removal and applying the real-space transpose yields
\begin{equation}\label{eq:fullgreen}
\begin{aligned}
G_h(z,k)=\tfrac12\bigl[&
f_{p0}(z)(\id-K_p)+f_{p1}(z)K_p\\
&+f_{h0}(z)(\id-\widehat K_h)+f_{h1}(z)\widehat K_h
\bigr].
\end{aligned}
\end{equation}
All kernels on the right are evaluated at \(k\). The residues at \(+s_0e_j\) and \(-s_0e_j\) are respectively
\begin{equation}\label{eq:residues}
\begin{aligned}
A_j^p&=\tfrac12\{u_j(\id-K_p)+v_jK_p\},\\
A_j^h&=\tfrac12\{u_j(\id-\widehat K_h)+v_j\widehat K_h\}.
\end{aligned}
\end{equation}
They are positive semidefinite, each sector sums to \(\id/2\), and their total is \(\id\). The hole sum reproduces \(\rho=\id/2\). Thus \(\im G(i\omega,k)\) is strictly negative definite for \(\omega>0\) and strictly positive definite for \(\omega<0\). These are properties of the actual electron Lehmann function, not additional assumptions on a rational ansatz.

Equation~\eqref{eq:scalar} implies \(f_{p0}(i\omega)=f_{p1}(i\omega)\) and \(f_{h0}(i\omega)=f_{h1}(i\omega)\) for every prescribed query. Consequently \eqref{eq:fullgreen} is scalar and target independent there. Expanding at infinity gives
\begin{equation}\label{eq:matrixmoments}
\mu_r(k)=\frac{s_0^r}{2}\bigl[1+(-1)^r\bigr]m_r\,\id,
\qquad 0\le r\le M .
\end{equation}
Both sectors have been matched separately; odd combined moments through order \(M\) vanish in this half-filled construction. At zero frequency, the common scalar inverse moments cancel and leave
\begin{equation}\label{eq:gzero}
G_h(0,k)=\frac{\delta}{\Lambda}
\bigl[K_p(k)-\widehat K_h(k)\bigr].
\end{equation}

The flat poles are many-body electron-addition and removal energies. Their residues \eqref{eq:residues} are positive transition-weight matrices, generally not orthogonal spectral projectors in electron space. The nontrivial bundle belongs to \(G_h(0,k)\), an inverse-energy-weighted particle/hole difference. It is therefore compatible with the obstruction to exactly flat Chern bands of strictly finite-range quadratic Hamiltonians~\cite{Chen2014}.

\subsection{Uniform control of the sign bundle}
For target layers applied in the order \(1,\ldots,J\), define
\begin{equation}\label{eq:F}
\begin{aligned}
W(\theta)&=e^{i\theta h_J}\cdots e^{i\theta h_1},\qquad
L=\sum_\ell\norm{h_\ell},\\
F(\theta)&=W(\theta)W(-\theta)^\dagger.
\end{aligned}
\end{equation}
The charged walks satisfy the exact identity
\begin{equation}\label{eq:factor}
K_p-\widehat K_h=\sin(2c\theta)\,\im F(\theta).
\end{equation}
Appendix~\ref{app:walk} gives the block-matrix calculation, including the hole convention. The matrix \(F\) is an algebraic helper for the circuit; it is not the physical many-body time evolution.

Let \(\eta=\min_k\min|\spec h(k)|>0\). Since \(F(-\theta)=F(\theta)^\dagger\), its imaginary part is odd, has derivative \(2h\) at zero, and obeys
\begin{equation}\label{eq:remainder}
\norm{\im F(\theta)-2\theta h}
\le\frac43 L^3|\theta|^3 .
\end{equation}
Choose a positive angle satisfying
\begin{equation}\label{eq:angle}
0<\theta<
\min\left\{\frac{\pi}{2c},\sqrt{\frac{3\eta}{4L^3}}\right\}.
\end{equation}
Then \eqref{eq:remainder} is smaller than \(\theta\eta\). The straight Hermitian interpolation between \(\im F(\theta)\) and \(2\theta h\) stays gapped, so their positive bundles agree up to homotopy. Equations~\eqref{eq:gzero}--\eqref{eq:factor} give
\begin{equation}\label{eq:greenbound}
\Ggap\ge\frac{\delta}{\Lambda}\sin(2c\theta)\theta\eta>0.
\end{equation}
For a finite target collection, one angle works for all targets. Together with strict definiteness away from zero frequency, this proves the Green-topology statements in Theorem~\ref{thm:main}. The product ground state and the charge-preserving finite-depth path prove the physical triviality. Under the gate-defined gauging described in Appendix~\ref{app:hall}, the ground-state Hall response vanishes explicitly.

\section{Sharp spectral budget and its cost}\label{sec:budget}
\subsection{The scalar optimization}
For probabilities \(u,v\) on \([a,b]\), impose equal moments through \(M\) and equal Cauchy transforms at \(i\beta\), \(\beta\in\Bcal\). Denote the maximum remaining inverse-moment separation by
\begin{equation}\label{eq:optimization}
\delta_*=\max_{u,v}\int_a^b\frac{d(u-v)(e)}e .
\end{equation}
The maximum ranges over the common data values as well as the measures. Thus \(\delta_*\) is a worst-case budget for the constraints, not an uncertainty interval for every measured data set.

Let \(w(z)\) be the inverse Joukowski coordinate outside \([a,b]\), defined by
\begin{equation}\label{eq:joukowski}
z=\frac{a+b}{2}+\frac{b-a}{4}(w+w^{-1}),\qquad |w(z)|<1.
\end{equation}
Set
\begin{equation}\label{eq:diskcoords}
\begin{aligned}
q&=\frac{\sqrt b-\sqrt a}{\sqrt b+\sqrt a},& r_0&=w(0)=-q,\\
r_\beta&=w(i\beta),&
t_\beta&=\left|\frac{r_0-r_\beta}{1-r_0r_\beta}\right|^2 .
\end{aligned}
\end{equation}
Each \(t_\beta\) lies strictly between zero and one.

\begin{theorem}[Sharp worst-case scalar separation]\label{thm:budget}
Maximizing over all pairs and their common data values subject to \eqref{eq:optimization},
\begin{equation}\label{eq:deltaopt}
\delta_*=(a^{-1}-b^{-1})q^M\prod_{\beta\in\Bcal}t_\beta .
\end{equation}
The maximum is attained by disjoint positive finite measures of the form \eqref{eq:weights} on \(N=M+2|\Bcal|+2\) nodes, including \(a,b\). No nonzero signed measure satisfying these constraints can be supported on fewer than \(N\) distinct nodes.
\end{theorem}

The factor \(a^{-1}-b^{-1}\) is the unconstrained inverse-moment range, each additional matched moment contributes \(q\), and each positive-frequency query contributes \(t_\beta\). For \(M=0\) and no queries, the endpoint measures give \(\delta_*=a^{-1}-b^{-1}\). A particular observed data set can have a smaller ambiguity than \eqref{eq:deltaopt}.

This is a specialization of classical approximation theory. When \(\Bcal\) is empty, \eqref{eq:deltaopt} is twice the best uniform degree-\(M\) polynomial approximation error for \(1/e\) on \([a,b]\); an explicit formula is given by Kraus, Vassilevski, and Zikatanov~\cite{Kraus2012}. The rational Chebyshev machinery goes back to Borwein, Erd\'elyi, and Zhang~\cite{Borwein1994}; fixed-pole implementations are given by Van Deun, Deckers, Bultheel, and Weideman~\cite{VanDeun2008}, with a recent multipoint Pad\'e treatment by Derevyagin and Meynig~\cite{DerevyaginMeynig2026}. These constructions supply the method; the residue-one normalization required here is derived in Appendix~\ref{app:minimax}. Wu and Yang give the polynomial moment-matching duality and alternating-measure construction~\cite[Sec.~2.2]{WuYang2021}. Appendix~\ref{app:minimax} supplies the required residue-normalized specialization, including a continuum certificate and the positive extremizers. The physical content is its realization in \eqref{eq:fullgreen}.

For a fixed charged walk define
\begin{equation}\label{eq:kappa}
\kappa_h=\min_k\min\bigl|\spec(K_p-\widehat K_h)\bigr|>0.
\end{equation}
The maximum Green gap available by changing the spectral measures in this family is exactly
\begin{equation}\label{eq:fixedwalkopt}
\max\Ggap=\frac{\kappa_h}{\Lambda}\delta_* .
\end{equation}
This does not optimize the circuit or all microscopic Hamiltonians. The lower bound \eqref{eq:greenbound} is a convenient uniform estimate of the fixed circuit factor, not a claim of its optimality.

\subsection{Quadratic bandwidth at fixed physical gap}
Hold \(a,\Lambda,\Bcal\), the target, and an admissible walk angle fixed as \(M\) increases. In particular \(\Delta_{\rm mb}=\Lambda a/2\) is fixed. The upper endpoint \(b=b_M\) may grow. Because the lower endpoint and energy conversion are fixed, growth of \(b_M\) is equivalent to growth of the positive charged bandwidth \(s_0(b_M-a)\).

\begin{corollary}[Bandwidth and orbital costs]\label{cor:resources}
Within the separate-sector construction above, a uniform positive Green gap requires \(b_M=\Omega(M^2)\). Conversely, \(b_M=\zeta M^2\), \(\zeta>0\), yields a strictly positive limiting optimum,
\begin{equation}\label{eq:asymptotic}
\begin{aligned}
\lim_{M\to\infty}\delta_*={}&
\frac{e^{-2\sqrt{a/\zeta}}}{a}\\
&\times
\prod_{\beta\in\Bcal}
\left|\frac{\sqrt a-\sqrt{a-i\beta}}
{\sqrt a+\sqrt{a-i\beta}}\right|^2>0 .
\end{aligned}
\end{equation}
The square roots have positive real part. The same limit holds for \(b_M=\zeta(M+1)^2\). For a fixed target, the least even \(n\) satisfying the disjoint-block capacity condition \eqref{eq:capacity} obeys
\begin{equation}\label{eq:orbital}
n=\log_2N+\frac32\log_2\log_2N+O(1).
\end{equation}
The atomic and conjugated local-term norms grow as \(\Theta(M^2)\) along this positive-margin sequence.
\end{corollary}

\begin{proof}
For \(x=\sqrt{a/b}\), \(\log[(1-x)/(1+x)]\le-2x\). Equations~\eqref{eq:deltaopt} and \(t_\beta<1\) imply
\begin{equation}\label{eq:upperbudget}
\delta_*\le a^{-1}e^{-2M\sqrt{a/b}}.
\end{equation}
Also \(\norm{K_p-\widehat K_h}\le1\), since both kernels are positive contractions. If a fixed positive Green margin is maintained, \eqref{eq:gzero} and \eqref{eq:upperbudget} force an eventual quadratic lower bound on \(b_M\). In particular \(b_M=o(M^2)\) forces every possible gap in this family to vanish.

For \(b=\zeta M^2\), \(q^M\to e^{-2\sqrt{a/\zeta}}\). Expansion of \eqref{eq:joukowski} gives
\[
w(z)=-1+\frac{2\sqrt{a-z}}{\sqrt b}+O(b^{-1}),
\]
which yields each factor in \eqref{eq:asymptotic}. All factors are nonzero because the query magnitudes are fixed and positive. Extremal measures attain the limit, and \eqref{eq:greenbound} turns it into a positive Green gap.

Finally \(\binom{n}{n/2-1}\asymp2^n/\sqrt n\), so \eqref{eq:capacity} is equivalent, up to fixed factors, to \(2^n\gtrsim Nn^{3/2}\). Solving this relation gives \eqref{eq:orbital}. The elementary bound \(nN\le2^n\) also shows the leading logarithmic necessity for this embedding. The local norm is \(\max(\Lambda a,\Lambda b/2)\), proving the last statement.
\end{proof}

The separate-sector hypothesis matters. The construction makes particle and hole moments agree individually, a stronger requirement than matching their combined electron moments. The lower bound does not cover other architectures that exploit cancellations between sectors. Likewise, \eqref{eq:orbital} is a resource count for disjoint spectral blocks in this Fock embedding, not a lower bound over all many-body realizations. Rescaling the sequence to bounded local norm makes its physical gap shrink.

\begin{figure*}[tb]
\centering\includegraphics[width=\textwidth]{c136_spectral_budget.pdf}
\caption{Spectral ambiguity and its resource cost from the retained exact formula and example data. (a) The worst-case scalar separation \(\delta_*\), for \(a=\Lambda=1\) and \(\Bcal=\{2\}\), under fixed, linear, or quadratic growth of \(b\). The quadratic sequence approaches \(0.01620314\). (b) Along that sequence, the dimensionless physical gap stays \(1/2\), while the dimensionless atomic norm grows as \(b/2\). (c) The least even orbital count \(n\) satisfying \eqref{eq:capacity}, on a separate count axis. (d) Disjoint positive weights for the \(M=8,b=81\) example; rationalized nodes have exactly recomputed weights. The curves concern separate particle/hole matching and the displayed Fock embedding.}\label{fig:budget}
\end{figure*}

\section{A complete 40-orbital example}\label{sec:example}
Take
\begin{equation}\label{eq:example}
a=\Lambda=1,\quad b=81,\quad
\Wcal=\{1\},\quad \Bcal=\{2\},\quad M=8 .
\end{equation}
The counts have different meanings: \(N=12\) is the number of positive spectral nodes, whereas \(n=10\) counts physical electron orbitals per site. The choice \(m=5\), \(n=10\), satisfies \(\binom{10}{4}=210\ge120=nN\). The local Fock space has dimension \(2^{10}=1024\). The circuit cell below contains four sites and hence forty electron orbitals. The exact scalar optimum is
\begin{equation}\label{eq:examdelta}
\delta_*=0.01921925164679259\ldots .
\end{equation}
The stored filter uses rational nodes approximating the continuum extremal nodes, followed by exact recomputation of the residues and weights. It is exactly feasible. Its agreement with \eqref{eq:examdelta} to the displayed digits is numerical; exact attainment is asserted for the continuum extremizer, not for rounded nodes.

Use the square-lattice targets
\begin{equation}\label{eq:qwz}
\begin{aligned}
h_{m_0,\chi}(k)=
\bigl[&\sin k_x\,\sigma_x+\chi\sin k_y\,\sigma_y\\
&+(m_0+\cos k_x+\cos k_y)\sigma_z\bigr]\oplus\id_8 .
\end{aligned}
\end{equation}
This uses the two-band Chern-insulator structure of Qi, Wu, and Zhang~\cite{QiWuZhang2006}, with signs and orientation fixed explicitly by \eqref{eq:chern} and \eqref{eq:qwz}. Choose \(c=4\), \(\theta=0.03\), and \((m_0,\chi)=(-1,+1),(-3,+1),(-1,-1)\). Each target has \(\eta=1\), and the layer-norm sums are \(L=5,7,5\), respectively. The angle is inside all three intervals \eqref{eq:angle}.

The matching-bond circuit has a \(2\times2\) cell, so the complete Bloch electron matrix has \(4n=40\) orbitals. The retained calculation applies the on-site, \(x\)-even, \(x\)-odd, \(y\)-even, and \(y\)-odd layers in that order, multiplying each new layer on the left. This fixes the finite-angle convention used for the numerical values below. Band folding preserves the total Chern number: integration over the reduced zone and its folded sectors covers the original zone once.

\begin{table}[tb]
\centering
\caption{Three models at the common resources \eqref{eq:example}. Every row has the same full data \(G(i,k)\) and \(\mu_0,\ldots,\mu_8\), state, and joint spectrum. Sampled gaps are from the retained \(29\times29\) calculation; the uniform bound is analytic.}\label{tab:example}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
\((m_0,\chi)\)&\(C_G\)&\(\operatorname{rank}P_G\)&Sampled \(\Ggap\)\\
\midrule
\((-1,+1)\)& \(+1\)&36& \(2.73771\times10^{-4}\)\\
\((-3,+1)\)& \(0\)&36& \(2.73944\times10^{-4}\)\\
\((-1,-1)\)& \(-1\)&36& \(2.73771\times10^{-4}\)\\
\midrule
\multicolumn{4}{@{}l}{Common uniform bound: \(\Ggap\ge1.37053\times10^{-4}\)}\\
\multicolumn{4}{@{}l}{Physical gap \(=0.5\); atomic norm \(=40.5\)}\\
\bottomrule
\end{tabular}
\end{table}

The positive rank \(36\) counts the sign subspace of \(G(0,k)\), not occupied particles: the common half-filled state has twenty electrons per four-site cell. The Chern values agree on the supplied \(17\times17\) and \(29\times29\) meshes. Their justification at all momenta is the uniform homotopy estimate, rather than mesh agreement alone. The retained microscopic calculation constructs the complete 1024-state on-site Hamiltonian, checks all 200 particle/hole flavor transfers with graded signs, and compares the resolvent formula with calculations retaining all 840 charged one-defect Fock states per sector in the folded cell. The retained microscopic discrepancy is below \(1.43\times10^{-13}\); a review rerun reproduced these checks with maximum discrepancy \(1.54\times10^{-13}\). These computations verify finite instances and conventions. The general claims follow from the analytic derivation.

Figure~\ref{fig:budget} shows why the bandwidth choice is consequential. At \(b_M=\max\{2,(M+1)^2\}\), the optimal inverse-moment difference tends to \(0.01620314\ldots\), and \eqref{eq:greenbound} yields a limiting certified Green margin of about \(1.15546\times10^{-4}\). At fixed narrow bandwidth the margin instead vanishes. The comparison changes the energy resources; it does not obtain additional matched moments at no cost.

\section{A measurement that resolves the ambiguity}\label{sec:certificate}
A prescribed finite query set and an adaptive query chosen using gap information are different observation models. The following elementary spectral bound makes that distinction quantitative.

\begin{proposition}[Low-frequency sign-bundle certificate]\label{prop:certificate}
Let \(G(z,k)=\int(z-E)^{-1}\,dA_k(E)\), where \(dA_k\) is a positive matrix measure, \(\int dA_k=\id\), and \(\supp A_k\) is disjoint from \((-\Delta,\Delta)\). Assume \(k\mapsto G(0,k)\) is continuous. Then
\begin{equation}\label{eq:certificate}
\norm{\re G(i\omega,k)-G(0,k)}
\le r(\omega,\Delta):=
\frac{\omega^2}{\Delta(\Delta^2+\omega^2)} .
\end{equation}
Suppose a continuous Hermitian measured field \(\widetilde G_\omega(k)\) obeys
\(\norm{\widetilde G_\omega-\re G(i\omega,\cdot)}_\infty\le\varepsilon\).
If its uniform gap exceeds \(r(\omega,\Delta)+\varepsilon\), its positive bundle is homotopic to that of \(G(0,k)\).
\end{proposition}

\begin{proof}
For real \(E\ne0\),
\[
\re\frac1{i\omega-E}-\frac1{-E}
=\frac{\omega^2}{E(E^2+\omega^2)} .
\]
Its magnitude is bounded by \(r(\omega,\Delta)\) on the spectral support. Integrating the scalar upper and lower bounds against the positive matrix measure proves \eqref{eq:certificate} without any commutativity assumption. The noise adds \(\varepsilon\) by the triangle inequality. A straight Hermitian interpolation to \(G(0,k)\) cannot close a gap larger than this total perturbation.
\end{proof}

For the example in Section~\ref{sec:example}, set \(\omega=10^{-3}\), \(\Delta=1/2\), and \(\varepsilon=10^{-5}\). The total radius is
\begin{equation}
r+\varepsilon=1.7999968000\ldots\times10^{-5}.
\end{equation}
Twice this radius is below the uniform true-gap bound in Table~\ref{tab:example}. Weyl's eigenvalue bound therefore ensures that every admissible continuous Hermitian noise field leaves a measured gap exceeding \(r+\varepsilon\), and the certificate succeeds. At the matched frequency \(\omega=1\), \(\re G(i,k)=0\) and it is inconclusive.

The certificate requires a continuous momentum field and certified uniform bounds. A minimum on a finite momentum mesh alone is insufficient; an interpolation or derivative bound is needed to turn it into a uniform statement. This positivity-and-gap argument specifies a boundary of the construction and is not a new continuation algorithm. Similarly, known finite pole locations and sufficiently many independent moments permit residue reconstruction by linear interpolation. Complete imaginary-axis data, an exact \(G(0,k)\), and prior complexity or diagnostic-gap constraints are not defeated by Theorem~\ref{thm:main}.

\section{Discussion and limits}\label{sec:discussion}
The construction separates three kinds of information. The common product state fixes all equal-time ground-state observations. The common joint spectrum fixes every energy and charge multiplicity, and hence the partition function at fixed thermodynamic parameters. The electron Green function also depends on matrix elements, which the circuit changes while leaving those two objects fixed. Finite moment and frequency constraints can erase the change at the prescribed observations without erasing its zero-frequency sign bundle.

The approximation calculation quantifies how much remains hidden. For fixed spectral endpoints, increasing the number of matched moments reduces the inverse-moment budget exponentially. Allowing a quadratic upper energy scale prevents that collapse within the stated architecture. The resulting positive diagnostic margin is paid for by a growing local norm and additional Fock-space capacity. The physical many-body gap alone does not supply this margin.

Several limitations are material. The microscopic operators are high-order conditional fermion interactions. No ordinary hopping-plus-two-body realization is established. Exact matching is fine tuned, and generic perturbation stability of the infinite-volume Green marker is not proved. All Green data here are at zero temperature. Isospectrality fixes partition functions but does not establish equality of finite-temperature matrix elements or response functions. The sharp support and bandwidth claims concern separate scalar particle/hole matching and the displayed embedding; they do not establish universal optimality. The half-filled example has no density-matrix purity gap.

Finally, the models all remain in one trivial physical phase. The differing integers are well-defined topology of electron response kernels. Their existence does not give different Hall conductances or make Green zeros into low-energy many-body eigenstates. Peralta Gavensky, Sachdev, and Goldman clarify how magnetic-response information can enter beyond the Green winding~\cite{Peralta2023}; the explicit gauging here is compatible with that distinction. The theorem is therefore a controlled test case for finite-data inference of Green topology, with an explicit resolving measurement and explicit resource costs.

\section*{Verification, availability, and contributions}
The continuum and physical claims have analytic proofs in this article. The accepted Lean companion verifies the constructive scalar matching core; Appendix~\ref{sec:verification} and Table~\ref{tab:verification} identify its boundary. Review checks reproduced all seventeen exact rational filters, the full local and charged-sector checks, and the walk identity on independent noncommuting examples. Finite-grid minimax comparisons and Chern meshes are consistency evidence, not continuum proofs. No fresh Lean compilation or extension was performed.

Editable sources, figure-generation code, retained analytic and formal evidence, and separate review-check results accompany the manuscript. The source/version index distinguishes saved papers, additional web readings, and access limits. A public archival location has not yet been assigned.

Mark Gladden conceived and directed the AbPh program through EQP AI, developed its prototype research workflow, and selected and supervised the research and manuscript tasks. Large language models contributed substantively to hypotheses, derivations, proof drafts, literature comparison, code, criticism, formalization, and writing. The review reported here is AI scientific review, distinct from external human peer review. The author thanks the cited researchers and the Lean and mathlib communities; citation implies neither participation nor endorsement.

\appendix
\section{Rational minimax certificate and extremal measures}\label{app:minimax}
Let \(s=|\Bcal|\) and \(d=M+2s+1=N-1\). The real constraint space is
\begin{equation}\label{eq:haar}
\begin{aligned}
\Vcal
&=\operatorname{span}\{1,e,\ldots,e^M\}\\
&\quad+\sum_{\beta\in\Bcal}\operatorname{span}\left\{
\frac{e}{e^2+\beta^2},\frac1{e^2+\beta^2}
\right\}\\
&=\left\{\frac{p(e)}{P(e)}:\deg p\le d-1\right\}.
\end{aligned}
\end{equation}
Polynomial division and partial fractions prove the second equality. Positivity of \(P\) on the interval makes \(\Vcal\) a \(d\)-dimensional Haar space: every nonzero member has at most \(d-1\) distinct zeros. The complex Cauchy constraints are exactly orthogonality of the signed measure \(u-v\) to the two real rational functions for each \(\beta\).

For any \(r\in\Vcal\) and any matching probabilities,
\begin{equation}\label{eq:dualupper}
\left|\int e^{-1}\,d(u-v)\right|
\le 2\norm{e^{-1}-r(e)}_\infty.
\end{equation}
We construct an approximant and a positive pair attaining equality, establishing the required instance of moment/approximation duality directly.

We use the classical Blaschke/Joukowski representation of rational Chebyshev functions~\cite{Borwein1994,VanDeun2008,DerevyaginMeynig2026}, normalized to give residue one at zero. Using the coordinates in \eqref{eq:diskcoords}, form the finite Blaschke product
\begin{equation}\label{eq:blaschke}
\begin{aligned}
\mathcal A(w)=w^M\frac{w-r_0}{1-r_0w}
\prod_{\beta\in\Bcal}
\frac{w-r_\beta}{1-\bar r_\beta w}
\frac{w-\bar r_\beta}{1-r_\beta w}.
\end{aligned}
\end{equation}
Its nonzero root multiset is closed under conjugation, so \(\mathcal A(1/w)=\mathcal A(w)^{-1}\). Write \(z=z(w)\) as in \eqref{eq:joukowski} and define
\begin{equation}\label{eq:error}
\begin{aligned}
E(z(w))&=\frac{\mathcal C}{2}
\bigl[\mathcal A(w)+\mathcal A(w)^{-1}\bigr],\\
\mathcal C&=\frac{2\mathcal A'(r_0)}{z'(r_0)}.
\end{aligned}
\end{equation}
The symmetry makes this a real rational function of \(z\). Its only finite poles are simple poles at \(0,\pm i\beta\), and its polynomial part has degree at most \(M\). The residue at zero is
\(\mathcal C z'(r_0)/(2\mathcal A'(r_0))=1\).
Consequently \(r_*(e)=e^{-1}-E(e)\) belongs to \(\Vcal\).

For \(w=e^{it}\), \(0\le t\le\pi\), one has \(|\mathcal A(w)|=1\). Its continuous phase increases from \(0\) to \(d\pi\), since
\begin{equation}\label{eq:phase}
\phi'(t)=M+
\sum_{r\in\{r_0,r_\beta,\bar r_\beta\}}
\frac{1-|r|^2}{|e^{it}-r|^2}>0.
\end{equation}
The coordinate \(e(t)=(a+b)/2+(b-a)\cos t/2\) runs from \(b\) to \(a\). Thus \(E\) has norm \(|\mathcal C|\) and attains alternating values at exactly \(d+1\) increasing extremal nodes \(a=e_0<\cdots<e_d=b\). Moreover \(\operatorname{sgn}\mathcal C=(-1)^{M+1}\) and \(\mathcal A(-1)=(-1)^{M+2s+1}\), so
\[
E(e_j)=(-1)^j|\mathcal C|.
\]
This agrees with the residue orientation starting positive at \(a\). An approximant improving strictly on \(|\mathcal C|\) would differ from \(r_*\) with alternating signs at those nodes. It would have at least \(d\) zeros, contradicting the Haar property. This proves minimax optimality on the continuum.

The constant is explicit. Since
\begin{equation}
\left|\mathcal A'(r_0)\right|
=\frac{q^M}{1-q^2}\prod_{\beta\in\Bcal}t_\beta,
\qquad
|z'(r_0)|=\frac{(b-a)(1-q^2)}{4q^2},
\end{equation}
we obtain
\begin{equation}
2|\mathcal C|
=\frac{16q^{M+2}}{(b-a)(1-q^2)^2}
\prod_{\beta\in\Bcal}t_\beta
=(a^{-1}-b^{-1})q^M\prod_{\beta\in\Bcal}t_\beta .
\end{equation}
This includes \(M=0\) and the empty-query case.

Now use these extremal nodes in \eqref{eq:pq}--\eqref{eq:weights}. The residues alternate, and their positive orientation makes the inverse moment positive. Since \(E(e_j)\) alternates at the same nodes, \eqref{eq:scalar} and \eqref{eq:dualupper} give
\[
\int e^{-1}\,d(u-v)=\int E\,d(u-v)=2|\mathcal C|.
\]
This proves attainment and \eqref{eq:deltaopt}.

For minimal support, suppose a nonzero matching signed measure has \(N'\le d\) distinct support points. Polynomial interpolation of degree at most \(N'-1\) allows a member \(p/P\in\Vcal\) to take arbitrary values at those points: interpolate the desired values multiplied by \(P\). In particular one can isolate each signed weight. Orthogonality to \(\Vcal\) would force every weight to vanish, a contradiction. Thus the union-support count is at least \(d+1\), attained by the extremal pair. The count refers to these scalar constraints, not a universal number of physical excitation levels.

\section{Walk factorization and the uniform error bound}\label{app:walk}
Suppress the momentum argument. Each target layer in \eqref{eq:walkgenerator} is \(J\otimes h_\ell\), where
\[
J=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
Removing the commuting \(c\id\) rotation, the product has block form
\begin{equation}
\begin{aligned}
U(\theta)&=\begin{pmatrix}A&-B\\B&A\end{pmatrix},\\
A+iB&=W(\theta),\qquad A-iB=W(-\theta).
\end{aligned}
\end{equation}
Unitarity gives \(AB^\dagger=BA^\dagger\). The bright-to-dark blocks entering the particle and effective hole kernels are, respectively,
\[
-A\sin(c\theta)-B\cos(c\theta),\qquad
-A\sin(c\theta)+B\cos(c\theta).
\]
Their Gram difference is
\(\sin(2c\theta)(AB^\dagger+BA^\dagger)\).
On the other hand,
\[
\im\bigl[(A+iB)(A-iB)^\dagger\bigr]
=AB^\dagger+BA^\dagger,
\]
which proves \eqref{eq:factor} with the retained layer order.

For the hole convention, the real-space walk constructed from \((c\id-h)^*\) is the complex conjugate of the corresponding walk for \(c\id-h\). The transpose in \eqref{eq:kernels} converts its compressed Gram matrix into that of this latter walk. In Bloch space the conjugation and the \(-k\) transpose must be used together; replacing them by an unqualified same-\(k\) conjugation would not implement the physical Lehmann function.

The product \(F(\theta)=W(\theta)W(-\theta)^\dagger\) contains the target layer exponentials once in each order. Their total generator-norm sum is \(2L\). Repeated differentiation of a product of unitaries bounds its third derivative by \((2L)^3\). Furthermore
\[
F(-\theta)=F(\theta)^\dagger,\qquad
(\im F)'(0)=2\sum_\ell h_\ell=2h .
\]
The imaginary part is odd, so its zeroth and second derivatives at zero vanish. Taylor's theorem therefore yields \eqref{eq:remainder} with coefficient \((2L)^3/3!=4L^3/3\). The estimate is uniform in volume because a matching layer is a direct sum of finite bond operators.

\section{Physical triviality and the specified gauge coupling}\label{app:hall}
Every circuit gate fixes the product state and conserves total charge for the ordinary on-site \(U(1)\) symmetry. Bond gates may transfer charge between sites. Continuously reducing the angles yields a gapped path to \(H_{\rm at}\). The fixed-charge local state \(\ket g\) can itself be changed to one determinant by an on-site charge-preserving unitary. Thus the construction is in the trivial atomic phase.

For an explicit electromagnetic coupling, attach the appropriate directed Peierls phase to each charged-defect transfer before forming the gates. Define
\[
H_h[A]=V_h[A]H_{\rm at}V_h[A]^\dagger.
\]
The gauged generators still annihilate \(\ket{\Psi_0}\), hence \(H_h[A]\ket{\Psi_0}=0\) for every static field in this coupling. Derivatives with respect to the field, including the current and contact terms, annihilate the ground state. In particular its Hall response vanishes. Twisted boundary conditions likewise have a constant ground-state section and zero many-body Chern number. This direct argument is consistent with the local commuting-projector obstruction of Kapustin and Fidkowski~\cite{Kapustin2019}.

The statement uses the specified microscopic gauge coupling. It is not a calculation of a bare Green bubble, nor a claim that every response follows from \(G\). Electron injection and other probes can detect its matrix elements. Finite-temperature response and generic perturbations require additional analysis.

\begin{table*}[t]
\centering
\caption{Evidence boundaries. An analytic result outside the accepted Lean scope is not thereby a missing argument. The manuscript supplies analytic proofs for those results; the formal companion verifies only the indicated scalar core.}\label{tab:verification}
\small
\begin{tabularx}{\textwidth}{@{}p{0.27\textwidth}p{0.29\textwidth}X@{}}
\toprule
Result & Basis in this manuscript and package & Accepted Lean coverage\\
\midrule
Finite positive pair; moment and complex-query matching; nonzero inverse separation
& Eqs.~\eqref{eq:pq}--\eqref{eq:scalar}; supplied exact arithmetic checks
& Constructive finite scalar statements, including the actual residues and normalization\\
Sharp continuum optimum; extremal nodes; minimum union-support count
& Theorem~\ref{thm:budget} and Appendix~\ref{app:minimax}; classical approximation literature
& Outside the accepted scope\\
Physical Fock embedding; local circuit; full electron Green matrix; sign-bundle homotopy
& Section~\ref{sec:construction} and Appendix~\ref{app:walk}; microscopic and folded-matrix checks
& Outside the accepted scope\\
Quadratic bandwidth law; orbital asymptotics; low-frequency certificate
& Corollary~\ref{cor:resources} and Proposition~\ref{prop:certificate}
& Outside the accepted scope\\
\bottomrule
\end{tabularx}
\end{table*}

\section{Verification scope}\label{sec:verification}
The accepted formal companion consists of two mathematical Lean modules. For arbitrary natural \(M\), a finite positive query set \(\Bcal\), and \(N=M+2|\Bcal|+2\) strictly ordered positive nodes in the specified interval, they use the actual numerator \(P=\prod_{\beta\in\Bcal}(X^2+\beta^2)\), the nodal polynomial \(Q\), and product-form simple-root residues. They derive the moment cancellations, both real rational query components, the real partial-fraction identity away from nodes after multiplication by \(Q\), and the nonzero inverse-moment identity. Normalizing the positive and negative parts of those residues then produces explicit nonnegative disjoint unit-mass weights. Equality of the moments and full complex Cauchy transforms at both signs of every query, together with positive inverse separation, are conclusions of the formal statements. They are not assumed matching hypotheses. This does not assert a global complex rational-function formalization. The empty-query case is included.

The formal object is an explicit finite weighted probability pair. No general measure-theoretic representation theorem is required. The normalization proof derives its strictly positive common mass; a separate alternating parity-sign formula is not among the accepted statements.

The companion's saved compiler receipts and axiom checks report successful acceptance of both canonical sources using standard Lean axioms. We inspected that supplied acceptance evidence and the source statements; we did not rerun Lean or extend its scope during manuscript preparation. The statement-to-source map, accepted source files, compiler receipts, and axiom audit accompany this manuscript. The original dependency manifest is not supplied, so the package does not claim a fresh pinned replay of the accepted Lean run.

The review's exact arithmetic reconstructed the retained residue normalization and all matching equations. Independent grid minimax comparisons cover five parameter choices, including zero moment order and empty query sets. These calculations corroborate, but do not establish, the continuum theorem. The physical rerun constructs a complete 1024-state on-site Hamiltonian and retains 840 one-defect charged Fock states per folded sector; it is not an entire-lattice many-body diagonalization. Original receipts and new review outputs are kept separately.

\bibliographystyle{unsrtnat}
\bibliography{c136_references}

\par\smallskip\noindent\textit{Manuscript license.} \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Copyright \textcopyright\ 2026 Mark Gladden.
\end{document}